\documentclass[11pt]{article}
\usepackage[margin=1.04in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[cmex10]{amsmath}
\usepackage{amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The vertex index of the Euclidean ball}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\vein}{vein}
\DeclareMathOperator{\tr}{tr}
\title{The vertex index of the Euclidean ball}
\author{Alon Schejter}
\date{}
\begin{document}
\maketitle
\vspace{-2.5em}
\begin{abstract}
We prove that the vertex index of the Euclidean unit ball in $\mathbb{R}^n$ is
$2n^{3/2}$, as conjectured by Bezdek and Litvak, and that the unique
minimizer up to orthogonal transformations is the circumscribed regular
cross-polytope. If a polytope with $m$ vertices contains the unit ball,
we also show that the sum of the squared vertex norms is at least
$mn^2/(m-n)$ and characterize equality. The proof uses the probabilities
with which the vertices occur in a boundary simplex chosen according to
cone volume.
\end{abstract}

\section{Introduction}

Among the polytopes containing the Euclidean unit ball $B_2^n$, which
one minimizes the sum of the Euclidean norms of its vertices?
A regular simplex circumscribed about $B_2^n$ has $n+1$ vertices, each
at distance $n$ from the origin. The regular cross-polytope
\[
 Q_n=\conv\{\pm\sqrt n\,e_j:1\le j\le n\}
     =\left\{x\in\R^n:\sum_{j=1}^n|x_j|\le\sqrt n\right\}
\]
contains $B_2^n$ by Cauchy--Schwarz. Its $2n$ vertices have total norm
$2n^{3/2}$, which is smaller than $n(n+1)$ for $n\ge2$.
We show that $Q_n$ is optimal even when the number and lengths of
the vertices are unrestricted.

Bezdek and Litvak \cite{BL} placed this question in a more general
setting. For an origin-symmetric convex body $K\subset\R^n$, let
$\|x\|_K=\inf\{t>0:x\in tK\}$ be the norm with unit ball $K$.
The \emph{vertex index} of $K$ is
\[
 \vein(K)=\inf\left\{\sum_{i=1}^m\|v_i\|_K\,\middle|\,
 K\subseteq\conv\{v_1,\dots,v_m\},\quad m\in\mathbb N\right\}.
\]
The infimum ranges over all finite point sets. The enclosing polytope
may be asymmetric, and we may discard any points that are not vertices
of its convex hull. Since $\|Ax\|_{AK}=\|x\|_K$ for every invertible
linear map $A$, the index is invariant under such maps. In particular,
all origin-centered ellipsoids in $\R^n$ have the same vertex index.

One motivation comes from the illumination parameter introduced by
Bezdek \cite{B}. An exterior point $p$ illuminates $x\in\partial K$ if
the ray from $p$ through $x$ enters the interior of $K$ beyond $x$.
The illumination parameter is the infimum of $\sum_i\|p_i\|_K$ over
finite sets of exterior points that illuminate the whole boundary.
It is at least $\vein(K)$, with equality for smooth bodies
\cite[Section~3]{BL}. For the Euclidean ball this relation is especially
simple. A point $p$ illuminates $x\in S^{n-1}$ precisely when
$\ip{p}{x}>1$. Containment of $B_2^n$ in $\conv\{p_i\}$ is equivalent to
$\max_i\ip{p_i}{x}\ge1$ for all $x\in S^{n-1}$. Dilating the vertices
by any factor greater than one makes the inequalities strict.

For every origin-symmetric convex body $K$ in $\R^n$, the estimates of
Gluskin and Litvak \cite[Theorem~4.1]{GL08}, \cite[Theorem~1.2]{GL12}
give
\[
 2n\le\vein(K)\le24n^{3/2}.
\]
Every origin-symmetric cross-polytope attains the lower bound, since
each of its $2n$ vertices has norm one in the corresponding gauge.
For the Euclidean ball, Bezdek and Litvak \cite[Theorem~A]{BL} obtained
the lower bound $n^{3/2}/\sqrt{2\pi e}$, which Gluskin and Litvak
\cite[Theorem~1.2]{GL12} improved to $n^{3/2}/\sqrt3$.
The values $4\sqrt2$ and $6\sqrt3$ in dimensions two and three appear
in \cite[Theorem~4.1(i)]{BL}. Our first result proves Conjecture~B of
\cite{BL} in every dimension and determines the equality case.

\begin{theorem}\label{one}
Let $v_1,\ldots,v_m$ be the vertices of a polytope $P\supseteq B_2^n$. Then
\begin{equation}\label{linear}
 \sum_{i=1}^m |v_i|\ge 2n^{3/2}.
\end{equation}
Equality holds precisely when $P$ is an orthogonal image of $Q_n$.
In particular, $\vein(B_2^n)=2n^{3/2}$.
\end{theorem}

For $m=2n$, Ivanov \cite[Theorem~1.1]{I} settled Zong's problem on
$2n$ half-spaces containing the ball. By polarity, his theorem implies
that if $2n$ points of common norm $r$ have convex hull containing
$B_2^n$, then $r\ge\sqrt n$. Ivanov asked whether the sum of their
squared norms is at least $2n^2$ when the norms are allowed to differ
\cite[Conjecture~4.1]{I}. This follows from Theorem~\ref{one} by
Cauchy--Schwarz. Keeping track of the individual vertex probabilities
in the proof gives the following bound for every $m>n$.

\begin{theorem}\label{two}
Under the same assumptions, put $k=m-n$. Then
\begin{equation}\label{quadratic}
 \sum_{i=1}^m |v_i|^2\ge \frac{mn^2}{m-n}.
\end{equation}
Equality holds precisely when $k$ divides $n$ and $P$ is the convex hull
of $k$ centered regular simplices of dimension $n/k$ and circumradius
$n/\sqrt{k}$ in mutually orthogonal subspaces.
\end{theorem}

The bound \eqref{quadratic} also holds for a list of $m$ points with
redundancies. Indeed, deleting redundant points decreases the sum or
leaves it unchanged, while $s/(s-n)$ decreases with $s>n$.

Ivanov \cite[Section~2]{I} triangulates the boundary of a polytope
and weights each simplex by the Gaussian measure of the cone it spans.
We use the same correspondence between a boundary simplex and a vertex
of the polar. Our weights are the relative volumes of the pyramids
over the simplices. They give a matrix identity in which each vertex
occurs with a coefficient taking the values zero and one. The variance
of this coefficient is at most $1/4$, which accounts for the factor $2$
in \eqref{linear}. Both theorems are immediate for intervals. Henceforth $n\ge2$.

\section{A probability distribution on boundary simplices}

Triangulate each facet of $P$ using only its own vertices. Such a
triangulation is obtained recursively by joining one vertex to triangulations
of the faces of codimension one that omit it. We need only that the
simplices cover each facet with disjoint relative interiors.

For each resulting $(n-1)$-simplex $F$, let $A_F$ be its area, $\nu_F$
the outer unit normal of its facet, and $h_F$ the distance from the origin
to the supporting hyperplane. Write $V$ for the volume of $P$.
Choose $F$ with probability
\[
 \mathbb P(F)=\frac{A_F h_F}{n V}.
\]
These are the relative volumes of the pyramids $\conv(\{0\}\cup F)$,
which cover $P$ with disjoint interiors. Set
\[
 X=\frac{\nu_F}{h_F},\qquad
 J_i=\mathbf{1}_{\{v_i\text{ is a vertex of }F\}},\qquad
 p_i=\E J_i.
\]
Here $J_i$ records membership in the chosen simplex, even when the
facet has more than $n$ vertices. In particular, $\sum_i J_i=n$ and
$\sum_i p_i=n$. Since $h_F\ge1$, the polar vertex $X$ satisfies $|X|\le1$.

The two identities we need are
\begin{equation}\label{identity}
 \E X=0,\qquad
 \E\left[X\left(\sum_i J_i v_i\right)^{\!\top}\right]=I_n .
\end{equation}
In fact, the divergence theorem applied to constants and coordinate functions
gives
\[
 \int_{\partial P}\nu(x)\,dS(x)=0,\qquad
 \int_{\partial P}\nu(x)x^\top\,dS(x)=V I_n.
\]
The first integral is $nV\E X$. The centroid of $F$ is the average of
its $n$ vertices, so the second integral is
\[
 \sum_F A_F\nu_F\left(\frac1n\sum_{v_i\in F}v_i\right)^{\!\top}
   =V\,\E\left[X\left(\sum_i J_i v_i\right)^{\!\top}\right].
\]
This proves \eqref{identity}. The boundary integral identity is classical.
For its facet-centroid form see Droniou and Eymard
\cite[Lemma~6.1]{DE}. Kania \cite[Proposition~4.1]{K} gives the
integral formula for arbitrary convex bodies.

To relate the identity to cone-volume measure, choose a uniform point
$Y$ of $F$ conditional on $F$. Then $\E[Y\mid F]=n^{-1}\sum_iJ_i v_i$.
The law of $Y$ on $\partial P$ has density $\ip{x}{\nu(x)}/(nV)$
with respect to surface area, and
\[
 X=\frac{\nu(Y)}{\ip{Y}{\nu(Y)}},\qquad
 \E[YX^\top]=\frac1n I_n .
\]
Hu and Ivaki \cite[Lemma~4.4]{HI} give the latter identity for smooth
strictly convex bodies. See also Lutwak, Yang and Zhang
\cite[Lemma~14]{LYZ02} for a related scalar volume formula.
In \eqref{identity} the expansion of the centroid retains the individual
indicators $J_i$. For simplicial $P$, dividing the first variation
formula of Alexander, Fradelizi and Zvavitch \cite[proof of Lemma~3.9]{AFZ}
by $V$ gives
\[
 \nabla_{v_i}\log V=\frac{1}{nV}\sum_{F\ni v_i}A_F\nu_F=\E[XJ_i].
\]

The same calculation recovers the lower bound of Gluskin and Litvak
\cite{GL08}. Indeed, \eqref{identity} holds for any polytope containing
the origin in its interior. If $K\subseteq P$ is an origin-symmetric
convex body, then $X\in P^\circ\subseteq K^\circ$, where
$K^\circ=\{y:\ip{x}{y}\le1\text{ for all }x\in K\}$.
Thus $|\ip{v_i}{X}|\le\|v_i\|_K$. Taking the trace and using $\E X=0$
gives
\[
 n=\sum_i \E\bigl[(J_i-\tfrac12)\ip{v_i}{X}\bigr]
 \le \tfrac12\sum_i\|v_i\|_K .
\]
For the Euclidean ball we first apply a linear map determined by the
second moments of the polar vertices. This allows us to recover the
additional factor $\sqrt n$ before taking the infimum.

\newpage
\section{The trace estimate}

Set $C=\E[XX^\top]$. By \eqref{identity}, any vector orthogonal to every
value of $X$ vanishes, so $C$ is positive definite. Also $\tr C=\E|X|^2\le1$.
For comparison, the quadratic form $nC$ defines the ellipsoid
$\Gamma_{-2}P$ of Lutwak, Yang and Zhang \cite[Eq.~$(11^*)$]{LYZ},
since $nC=V^{-1}\sum_F (A_F/h_F)\nu_F\nu_F^\top$.

Write $r_i=|v_i|$, $u_i=v_i/r_i$ and $Y_i=\ip{u_i}{C^{-1/2}X}$.
Then $\E Y_i=0$ and $\E Y_i^2=1$. Multiply the matrix identity in
\eqref{identity} on the left by $C^{-1/2}$ and take the trace. Applying
Cauchy--Schwarz to each summand gives
\begin{equation}\label{trace}
 \tr C^{-1/2}=\sum_i r_i\,\E[(J_i-p_i)Y_i]
   \le\sum_i r_i\sqrt{p_i(1-p_i)} .
\end{equation}
On the other hand, Jensen's inequality for $t\mapsto t^{-1/2}$ applied
to the eigenvalues of $C$ gives
\begin{equation}\label{jensen}
 \tr C^{-1/2}\ge n\left(\frac{\tr C}{n}\right)^{-1/2}\ge n^{3/2}.
\end{equation}
Combining \eqref{trace} and \eqref{jensen} with $p_i(1-p_i)\le1/4$ proves
\eqref{linear}. For \eqref{quadratic}, use $\sum_i p_i=n$ to obtain
\[
 n^3\le\left(\sum_i r_i\sqrt{p_i(1-p_i)}\right)^2
 \le \left(\sum_i r_i^2\right)\left(n-\sum_i p_i^2\right)
 \le \left(\sum_i r_i^2\right)\left(n-\frac{n^2}{m}\right).
\]

The same argument quantifies the effect of the number of vertices. Put
$r_*=\min_i r_i\ge1$, since every vertex lies outside the interior of $B_2^n$.
By Cauchy--Schwarz, $\sum_i\sqrt{p_i(1-p_i)}\le\sqrt{n(m-n)}$.
Subtracting twice the bound in \eqref{trace} from the sum of the norms
and using \eqref{jensen}, we get
\begin{align*}
 \sum_i r_i-2n^{3/2}
 &\ge \sum_i r_i\bigl(1-2\sqrt{p_i(1-p_i)}\bigr)\\
 &\ge r_*\bigl(m-2\sqrt{n(m-n)}\bigr)
  =r_*\bigl(\sqrt{m-n}-\sqrt n\bigr)^2.
\end{align*}
In particular, in dimension four we have
$\sum_i r_i\ge16+(\sqrt{m-4}-2)^2$.

\section{Equality}

Suppose equality holds in either \eqref{linear} or \eqref{quadratic}.
Equality in \eqref{jensen} forces $C=I_n/n$. In \eqref{linear} we must
have $p_i=1/2$ for all $i$, hence $m=2n$. In \eqref{quadratic} we must
have $\sum_i p_i^2=n^2/m$. Thus in both cases $p_i=p=n/m$ for every $i$.
Equality in each application of Cauchy--Schwarz in \eqref{trace} now gives
\begin{equation}\label{levels}
 \sqrt n\,\ip{u_i}{X}=\frac{J_i-p}{\sqrt{p(1-p)}}
\end{equation}
for every simplex, since each occurs with positive probability. Each
vertex occurs in some simplex, where $\ip{v_i}{X}=1$. Substitution into
\eqref{levels} gives $r_i=\sqrt{np/(1-p)}=n/\sqrt k$ for every $i$.
Writing $q=n/k$, we obtain
\begin{equation}\label{values}
 \ip{v_i}{X}=
 \begin{cases}
  1 & \text{if } J_i=1,\\
  -q & \text{if } J_i=0.
 \end{cases}
\end{equation}
In particular every facet is a simplex, since an omitted vertex of the
same facet would have inner product $1$. Moreover, for the matrix
$D=[v_1\ \cdots\ v_m]$, equations \eqref{identity} and \eqref{levels}
yield
\begin{equation}\label{tight}
 I_n=\sum_i \E[XJ_i]v_i^\top
   =\frac{\sqrt{p(1-p)}}{\sqrt n\,r_1}\,DD^\top.
\end{equation}

For equality in \eqref{linear}, we have $k=n$ and $q=1$. By \eqref{values},
every $-v_i$ satisfies every facet inequality of $P$, so $P=-P$. Its
$2n$ vertices form $n$ antipodal pairs. By \eqref{tight}, the square
matrix with one unit vector from each pair as columns has product with
its transpose equal to $I_n$. Hence the directions are orthonormal.
Conversely, $\conv\{\pm\sqrt n\,e_j:1\le j\le n\}$ contains $B_2^n$
because $\sum_j |x_j|\le\sqrt n\,|x|$, and its vertex norms sum to
$2n^{3/2}$. This proves Theorem~\ref{one}.

For equality in \eqref{quadratic}, \eqref{values} shows that $P$ is
a simplicial two-level polytope. In other words, for every facet all
vertices outside it lie in a single parallel hyperplane.
Grande \cite[Corollary~2.3.8]{G} classified the combinatorial types
of such polytopes as direct sums of simplices of equal dimension.
We give a direct argument that determines the Euclidean geometry of $P$
under \eqref{tight}.

Fix a facet with vertices
$w_1,\ldots,w_n$. These form a basis because they are affinely independent
and their affine hull misses the origin. Express the remaining vertices
as $z_j=\sum_i a_{ij}w_i$, $1\le j\le k$. Evaluating at the chosen facet's
polar vertex gives $\sum_i a_{ij}=-q$. Across the ridge that omits
$w_i$, the adjacent facet contains the other $n-1$ basis vertices and
exactly one $z_j$. At its polar vertex $X'$ we have
\[
 \ip{z_j}{X'}=\sum_{\ell=1}^n a_{\ell j}-(1+q)a_{ij}
              =-q-(1+q)a_{ij}\in\{1,-q\}.
\]
Consequently each row of $(a_{ij})$ contains one $-1$ and otherwise zeros.
Each column therefore contains exactly $q$ entries equal to $-1$, so
$q$ is an integer.

Group each $z_j$ with the $q$ basis vertices having coefficient $-1$
in its expansion. These $k$ groups partition the vertices and each group
sums to zero. Their indicator vectors are independent and span $\ker D$,
whose dimension is $k$. By \eqref{tight}, $D^\top D$ is a positive
multiple of the orthogonal projection onto $(\ker D)^\perp$. With the
columns ordered by group, this projection is block diagonal with blocks
\[
 I_{q+1}-\frac{1}{q+1}\mathbf{1}\mathbf{1}^\top .
\]
Thus the groups form centered regular simplices in mutually orthogonal
subspaces.

Conversely, let $P$ be the convex hull of the simplices in Theorem~\ref{two}.
Each has inradius $(n/\sqrt k)/q=\sqrt k$, since the facet opposite a
vertex $v$ has center $-v/q$ and is perpendicular to $v$. Decompose
$x=\sum_{j=1}^k x_j$ along the orthogonal subspaces. Then
\[
 \max_{v\in P}\ip{v}{x}\ge\sqrt k\max_j|x_j|\ge |x|,
\]
so $P$ contains $B_2^n$. All $m$ simplex vertices remain extreme, as
they are distinct and lie on a common sphere. Their squared norms sum
to $mn^2/k$, proving Theorem~\ref{two}.

\section{Coverings by equal spherical caps}

Consider coverings of $S^{n-1}$ by $n+k$ equal caps, where $1\le k\le n$.
For $n\ge4$, B\"or\"oczky and Wintsche \cite[Conjecture~1.3]{BW}
conjectured that the centers in every optimal covering form $k$ inscribed
regular simplices in mutually orthogonal subspaces of dimensions
$\lfloor n/k\rfloor$ and $\lceil n/k\rceil$.
They settled $k=2$ in \cite[Theorem~1.4]{BW}.
See also \cite[Section~1]{LSS}. Tikhomirov \cite{T} proved that the radius $\varphi$ of such a covering
satisfies $\cos\varphi\le C\sqrt k/n$ for an absolute constant $C$.
Theorem~\ref{two} gives the following consequence.

\begin{corollary}\label{caps}
If $n+k$ closed spherical caps of common angular radius $\varphi$ cover
$S^{n-1}$, where $1\le k\le n$, then
$\cos\varphi\le\sqrt k/n$.
The minimum radius equals $\arccos(\sqrt k/n)$ if and only if $k$ divides
$n$. In that case the optimal centers are exactly the vertices of $k$
origin-centered regular simplices of dimension $n/k$ in mutually
orthogonal subspaces.
\end{corollary}

\begin{proof}
Suppose $\varphi<\pi/2$, since otherwise the inequality is strict.
For centers $u_1,\dots,u_{n+k}$ the covering condition is
$\max_i\ip{x}{u_i}\ge\cos\varphi$ for all $x\in S^{n-1}$. Equivalently,
\[
 B_2^n\subseteq\conv\{u_i/\cos\varphi:1\le i\le n+k\}.
\]
Theorem~\ref{two} yields $(n+k)/\cos^2\varphi\ge(n+k)n^2/k$.
In case of equality the centers must be distinct, since deleting
a repeated center would strictly improve the bound. Distinct points
on a sphere are vertices of their convex hull. The equality statement
now follows in both directions from Theorem~\ref{two}. A minimum exists
by compactness, since $\min_{|x|=1}\max_i\ip{x}{u_i}$ is continuous in
the centers.
\end{proof}

Thus Corollary~\ref{caps} proves the conjectured description when
$k$ divides $n$. The case $k=n$ recovers Ivanov's result
\cite[Theorem~1.1]{I}. For $k\nmid n$ the bound is strict, so this
argument does not determine the optimal radius.


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{2pt}
\raggedright
\bibitem{AFZ}
M. Alexander, M. Fradelizi and A. Zvavitch,
\href{https://doi.org/10.1007/s00454-019-00072-3}{Polytopes of maximal volume product},
\emph{Discrete Comput. Geom.} \textbf{62} (2019), 583--600.
\bibitem{B}
K. Bezdek, Research problem 46,
\emph{Period. Math. Hungar.} \textbf{24} (1992), 119--121.
\bibitem{BL}
K. Bezdek and A. E. Litvak,
\href{https://doi.org/10.1016/j.aim.2007.04.016}{On the vertex index of convex bodies},
\emph{Adv. Math.} \textbf{215} (2007), 626--641.
\bibitem{BW}
K. B\"or\"oczky, Jr. and G. Wintsche,
\href{https://doi.org/10.1007/978-3-642-55566-4_10}{Covering the sphere by equal spherical balls},
in \emph{Discrete and Computational Geometry}, Algorithms Combin.
\textbf{25}, Springer, Berlin, 2003, 235--251.
\bibitem{DE}
J. Droniou and R. Eymard,
\href{https://doi.org/10.1007/s00211-006-0034-1}{A mixed finite volume scheme for anisotropic diffusion problems on any grid},
\emph{Numer. Math.} \textbf{105} (2006), 35--71.
\bibitem{GL08}
E. D. Gluskin and A. E. Litvak,
\href{https://doi.org/10.1007/s00454-008-9075-9}{Asymmetry of convex polytopes and vertex index of symmetric convex bodies},
\emph{Discrete Comput. Geom.} \textbf{40} (2008), 528--536.
\bibitem{GL12}
E. D. Gluskin and A. E. Litvak,
\href{https://doi.org/10.1007/978-3-642-29849-3_14}{A remark on vertex index of the convex bodies},
in \emph{Geometric Aspects of Functional Analysis}, Lecture Notes in Math.
\textbf{2050}, Springer, Berlin, 2012, 255--265.
\bibitem{G}
F. Grande, \href{https://refubium.fu-berlin.de/handle/fub188/13395}{\emph{On $k$-level matroids: geometry and combinatorics}},
Ph.D. thesis, Freie Universit\"at Berlin, 2015.
\bibitem{HI}
Y. Hu and M. N. Ivaki,
\href{https://doi.org/10.1093/imrn/rnaf062}{Stability of the cone-volume measure with near constant density},
\emph{Int. Math. Res. Not. IMRN} \textbf{2025} (2025), no.~6, rnaf062.
\bibitem{I}
G. Ivanov,
\href{https://arxiv.org/html/2609.38394v3}{Zong's problem on $2d$ half-spaces containing the unit ball},
\href{https://arxiv.org/abs/2609.38394v3}{arXiv:2609.38394v3} (2026).
\bibitem{K}
T. Kania, \href{https://arxiv.org/abs/2510.16501v2}{Higher traces as boundary averages on finite-dimensional normed spaces}, arXiv:2510.16501v2 (2026).
\bibitem{LSS}
A. E. Litvak, M. Sonnleitner and T. Szczepanski,
\href{https://doi.org/10.1007/s00454-025-00812-8}{Minimal dispersion on the sphere},
\emph{Discrete Comput. Geom.} \textbf{76} (2026), 1293--1321.
\bibitem{LYZ}
E. Lutwak, D. Yang and G. Zhang,
\href{https://doi.org/10.1215/S0012-7094-00-10432-2}{A new ellipsoid associated with convex bodies},
\emph{Duke Math. J.} \textbf{104} (2000), 375--390.
\bibitem{LYZ02}
E. Lutwak, D. Yang and G. Zhang,
\href{https://doi.org/10.1215/S0012-9074-02-11212-5}{The Cram\'er--Rao inequality for star bodies},
\emph{Duke Math. J.} \textbf{112} (2002), 59--81.
\bibitem{T}
K. E. Tikhomirov,
\href{https://doi.org/10.1007/s00454-014-9639-9}{On the distance of polytopes with few vertices to the Euclidean ball},
\emph{Discrete Comput. Geom.} \textbf{53} (2015), 173--181.
\end{thebibliography}
\end{document}